\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=0.8in,bottom=0.8in,left=0.88in,right=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\left\langle #1, #2 \right\rangle}

\title{Directional Cocoercivity for Four Unit Vectors\\
(MathOverflow 516643), Verified in Lean~4}

\author{Chapman Voris\\
\small Georgia Institute of Technology\\
\small \textit{Independent research}\\
\small \url{https://github.com/clearspring3/four-point-weber-lean4}}

\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove the directional cocoercivity inequality for four unit vectors
posed in MathOverflow question~516643: if $x_1,\dots,x_4$ are unit
vectors in a real Euclidean space $\R^k$ whose convex hull contains
the origin, $v = \sum_{i=1}^4 x_i$, and $sv \ne 2x_i$ for all
$s \in [0,1]$ and all $i$, then for every $t \in [0,1]$,
\[
  \norm{\sum_{i=1}^{4} \frac{2x_i - tv}{\norm{2x_i - tv}} - (1-t)v}
  \le t\norm{v}.
\]
The proof holds over the full closed interval $t \in [0,1]$ in every
finite dimension $k$, including the degenerate case $v = 0$. Centering
the four vectors at $W = v/2$ yields opposite-edge symmetry of the
resulting Gram matrix, while complementary convex weights give a kernel
relation restricting the number of positive matching inner products to
at most one. A scalar margin reduction splits the remaining estimate
into two parameter regimes, closed by exact integer
polynomial certificates verified both inside Lean~\texttt{v4.36.0}
(54 modules, standard axioms only, matching the statement of
\texttt{formal-conjectures} PR~\#13268) and by an independent exact
arithmetic Python checker.
\end{abstract}

\section{Introduction}

Let $x_1,\dots,x_4$ be unit vectors in a finite-dimensional real
Euclidean space $\R^k$ such that $0 \in \operatorname{conv}\{x_1,x_2,x_3,x_4\}$.
Set $v = \sum_{i=1}^{4} x_i$, and consider the four-point Fermat--Weber
functional $F(z) = \sum_{i=1}^{4} \norm{z - 2x_i}$. Assume the
noncollision condition $sv \ne 2x_i$ for all $s \in [0,1]$ and all
$i \in \{1,2,3,4\}$. Writing
\[
  U(t) = \sum_{i=1}^{4} \frac{2x_i - tv}{\norm{2x_i - tv}},
\]
noncollision gives $\nabla F(tv) = -U(t)$ and $\nabla F(0) = -v$, so
$\delta(t) = v - U(t) = \nabla F(tv) - \nabla F(0)$. The directional
cocoercivity inequality posed by Paradox on MathOverflow~\cite{mo516643}
and Mathematics Stack Exchange~\cite{mse5153729} asserts that
$\norm{\delta(t)}^2 \le 2\ip{\delta(t)}{tv}$ for every $t \in [0,1]$,
which expands identically to $\norm{\delta(t) - tv}^2 \le \norm{tv}^2$,
or equivalently
\begin{equation}\label{eq:main}
  \norm{U(t) - (1-t)v} \le t\norm{v}
  \qquad \forall\, t \in [0,1].
\end{equation}

\begin{theorem}[Main Result; \texttt{Mathoverflow516643.directional\_bound}]
\label{thm:main}
For every $k \in \mathbb{N}$ and all unit vectors
$x_1,\dots,x_4 \in \R^k$ with $0 \in \operatorname{conv}\{x_1,\dots,x_4\}$,
writing $v = \sum_{i=1}^{4} x_i$, if $sv \ne 2x_i$ for every
$s \in [0,1]$ and $i \in \{1,2,3,4\}$, then~\eqref{eq:main} holds for
every $t \in [0,1]$.
\end{theorem}

Earlier partial results include the antipodal case and Hessian
limitations noted in~\cite{omega29127}, the range $t \in [0,2/3]$,
endpoint, and restricted families in~\cite{sniper}, and proofs of the
endpoint and a terminal interval using opposite-edge symmetry~\cite{ranbaixin},
near-antipodal configurations~\cite{near}, and a three-forward
condition~\cite{forward}, all by Ranbaixin. To the author's knowledge (based on public
searches as of 1~January~2027), Theorem~\ref{thm:main} is the first
complete proof covering the full closed interval $t \in [0,1]$ in every
finite dimension.

The Lean~\texttt{v4.36.0} formalization adapts the statement proposed
in \texttt{formal-conjectures} PR~\#13268~\cite{fc13268}
(Apache-2.0, changing imports and removing classification tags).

\section{Geometry and Scalar Margin Reduction}

Write $W = v/2 = \frac{1}{2}\sum_{i=1}^{4} x_i$ and $\rho = \norm{W}$.
Then~\eqref{eq:main} is equivalent to
\[
  \norm{\sum_{i=1}^{4} \frac{x_i - tW}{\norm{x_i - tW}} - 2(1-t)W}^2
  \le 4t^2\rho^2,
\]
with noncollision $x_i \ne tW$ for all $t \in [0,1]$ and all $i$.

\begin{lemma}[Complementary weights; \texttt{WeberWeights}]\label{lem:weights}
There exist convex weights $\beta_1,\dots,\beta_4 \in [0, 1/2]$ with
$\sum_{i=1}^{4}\beta_i = 1$ and $\sum_{i=1}^{4} \beta_i x_i = W$.
Moreover, $\rho < 1$.
\end{lemma}

\begin{proof}
Since $0 \in \operatorname{conv}\{x_1,\dots,x_4\}$, pick convex weights
$\alpha_i \ge 0$ with $\sum_i \alpha_i = 1$ and $\sum_i \alpha_i x_i = 0$.
By the triangle inequality,
$\alpha_i = \norm{\alpha_i x_i} = \norm{\sum_{j \ne i}\alpha_j x_j} \le 1 - \alpha_i$,
so $\alpha_i \le 1/2$. Setting $\beta_i = 1/2 - \alpha_i$ gives
$\beta_i \in [0, 1/2]$, $\sum_i \beta_i = 1$, and
$\sum_i \beta_i x_i = W$. Consequently $\rho \le 1$, and equality
would imply $\sum_i \beta_i \norm{x_i - W}^2 = 0$, contradicting
noncollision at $t = 1$.
\end{proof}

When $\rho = 0$ (i.e., $v = 0$), the inequality reduces to
$\norm{\sum_i x_i - \sum_i x_i} = 0 \le 0$. We therefore assume
$\rho \in (0,1)$, prove the inequality for all $t \in (0,1)$, and
obtain the endpoints $t = 0, 1$ by continuity (since noncollision holds
on the closed interval $[0,1]$).

For any scale parameter $h > 0$, let $d_i = h\norm{x_i - tW}$, sorted
as $x \le y \le z \le w$, and define
\begin{align*}
  K &= \tfrac{1}{4}\sum_{i=1}^{4} d_i^2, &
  L &= h^2 t\rho^2, &
  A &= h^2 - K = (1-t)L, \\
  F &= h^2 - L, &
  E &= F - A = K - L, &
  C &= \frac{AF}{L}.
\end{align*}
Direct expansion gives $\sum_i \beta_i d_i^2 = E$. Throughout, reorder
the vectors and weights together with the distances. Since $\beta_1\le1/2$,
\[
 E\ge\beta_1 x^2+(1-\beta_1)y^2\ge (x^2+y^2)/2.
\] Since
$|d_i - h| \le ht\rho = \sqrt{K - F}$ (and in particular $w < 2h$),
we have the bracket
\[
  \ell := A + \frac{x^2 + y^2}{2} \le F \le H := K - \max\{(h-x)^2, (w-h)^2\}.
\]
Let $D = xyzw$, $a_i = h/d_i$, $S = \sum_i a_i$, $T = \sum_i 1/a_i$,
and define
\[
  2J = D\left\{4t^3\rho^2 - 4 + (1-t)\left[(S-2)\left(T - \frac{F}{h^2}S + \frac{2A}{h^2}\right) + \frac{F}{h^2}\sum_{i=1}^{4} a_i^2\right]\right\}.
\]

Consider the centered vectors $Y_i = x_i - W$ and their scaled Gram
matrix with entries $g_{ij} = th^2 \ip{Y_i}{Y_j}$. Its diagonal
entries are $g_{ii} = d_i^2 - C$. Because $2W = \sum_i x_i$ and
$\norm{x_i} = 1$, opposite edges of any pairing into two disjoint pairs
have equal inner products. Denote the three matching values by
$c_1, c_2, c_3$. Summing the matrix gives $\sum_j c_j = -(E - C)$, and
Lemma~\ref{lem:weights} implies $\beta$ lies in its kernel.

\begin{lemma}[At most one positive matching; \texttt{exclude\_positive\_cross}]\label{lem:poscross}
At most one of $c_1, c_2, c_3$ is strictly positive.
\end{lemma}

\begin{proof}
If two distinct matchings were strictly positive, their union would
form all four cross edges of a bipartition $\{1,2,3,4\} = I \sqcup I^c$
into two pairs. Put $A_I=\sum_{i\in I}\beta_iY_i$ and define $A_{I^c}$ similarly.
The kernel relation gives $A_I+A_{I^c}=0$, so
$\ip{A_I}{A_{I^c}}=-\norm{A_I}^2\le0$.
If both parts have positive $\beta$-weight this contradicts strict
positivity of all cross entries; if one part has zero $\beta$-weight,
dotting the vanishing sum on the other part with a vector from the
empty-weight part gives the same contradiction.
\end{proof}

For each matching $j$, write $B_{ij} = d_i d_{j(i)}$ where $j(i)$ is
the partner of $i$. Using $2th^2\ip{Y_i}{W} = E - d_i^2$ and expanding
$\norm{\sum_i a_i Y_i + (1-t)(S-2)W}^2$, multiplying the desired margin
(right-hand side minus left-hand side) by $tD/2$ yields
\[
  J - \sum_{j=1}^{3} c_j \left(B_{ij} + \frac{D}{B_{ij}}\right)
  \qquad \text{for every } i.
\]
Choose the unique positive matching if one exists, and any matching
otherwise; denote its two edge products by $p, q$, put $P = \min(p,q)$,
and write $B_i$ for the chosen product at $i$. By Cauchy--Schwarz and
$(uv-C)^2 - (u^2-C)(v^2-C) = C(u-v)^2$, this matching entry is at most
$P - C$. With normalized weights $\lambda_i = \beta_i d_i / \sum_k \beta_k d_k$,
the kernel equation yields
$\sum_i \lambda_i \sum_j c_j / B_{ij} = -1 + C\sum_i \lambda_i / d_i^2$.
For any $G \in [0, \sqrt{D}]$, define $R_G(B) = (B - G)^2 / B$ and
expand $B + D/B = 2G + (D - G^2)/B + R_G(B)$. Dropping the nonpositive
entries' nonnegative penalties gives the scalar lower bound
(\texttt{harmonic\_reduction}):
\begin{equation}\label{eq:marginG}
  J + 2(E - C)G + (D - G^2)(1 - CV) - (P - C)\sum_{i=1}^{4}\lambda_i R_G(B_i),
\end{equation}
for any upper bound $V \ge \left(\sum_i \beta_i / d_i\right) / \left(\sum_i \beta_i d_i\right)$.

Setting $G = 2D/(p+q)$ yields $R_G(B_i) = B_i(p-q)^2/(p+q)^2$. Using
$(P-C)B_i \le D - Cq$, it suffices to show
\begin{equation}\label{eq:Y}
  Y := J + 2(E - C)G + C(D - G^2)\left(\frac{1}{p} - V\right) \ge 0.
\end{equation}

\section{Second Choice of \texorpdfstring{$G$}{G} and Endpoint Comparison}

When $p = xy$, $q = zw$, and $F < 2D/(p+q)$ (so $D > F^2 > E^2$), we
also use $G = F$ in~\eqref{eq:marginG}. Define
\[
  H_i^0 = E^2 + D\left(1 - \frac{2E}{K}\right) - p R_E(B_i).
\]

\begin{lemma}[Endpoint comparison; \texttt{endpoint\_physical}]\label{lem:endpoint}
Under $p = xy$, $q = zw$, and $D > F^2 > E^2$, we have
$\sum_{i=1}^{4} \lambda_i H_i^0 \ge 0$.
\end{lemma}

\begin{proof}
For this proof only, denote the normalized lengths in the two pairs by
$(x,z)$ and $(y,w)$, respectively, dividing each original length by
$\sqrt E$ and preserving the order within each pair. Thus
$x\le z\le y\le w$, and $x\le1$ since the weighted mean of the
normalized squared lengths is $1$. Put $p'=xz=p/E$, $q'=yw=q/E$ and
$k=K/E>1$. Multiplication of $H_i^0$ by $k/(p'E^2)$ gives the two values
\[
 U=2k-p'-q'+(q'-p')(k-1),\qquad
 V_0=2(k-q')+\frac{(q'-p')k}{p'q'}.
\]
The square identities \texttt{endpoint\_small} and
\texttt{endpoint\_large} in \texttt{WeberProof.lean} bound the value
at each length $d$ below by $2(k-1)(1-d^2)$. We compare against
$2(k-1)x(1/d - d)$, whose $\lambda$-mean is zero. For $d \le 1$ this
follows from $x \le d$; for $d > 1$ it holds whenever the value is
nonnegative, and $U \ge 0$ by AM--GM.

If $V_0<0$, then $q'>k$ and the preceding square bound forces
$y>1$. Since $1/d-d$ decreases with $d$, it suffices to check $d=y$.
Set $X=x/y$, $Z=z/y$, $W'=w/y$, $N=k/y^2$, and $T'=y^2$. Then
\[
 4N=X^2+Z^2+1+W'^2<4W'.
\]
Thus $0<X\le1$, $1\le W'<4$, and $X\le Z<7/4$ since
$Z^2<3-(W'-2)^2$. The desired difference
$V_0-2(k-1)x(1/y-y)$ is twice the quadratic
\[
 NX T'^2-\big[W'+X-N(1-X)\big]T'+X+
 \frac{(W'-XZ)N}{2XZW'}.
\]
Its leading coefficient is positive, so it suffices to show that the
negative of its discriminant, multiplied by $ZW'$, is nonnegative:
\[
 4NX^2 ZW'+2(W'-XZ)N^2-ZW'\big[W'+X-N(1-X)\big]^2\ge0.
\]
Lean proves this on the larger domain allowing $Z>1$ as well.
The splits $Z\le1$ or $Z>1$ and $W'<3$ or $W'\ge3$ give four regions.
The corresponding exact integer certificates
(\texttt{disc0}--\texttt{disc3} in \texttt{WeberEndpoint.lean},
cross-checked in \texttt{verify\_disc.py}) verify nonnegativity.
\end{proof}

Returning to the original scale, set
$\gamma = (1 - C/p)(D - F^2)/(D - E^2) \ge 0$ and subtract
$\gamma \sum_i \lambda_i H_i^0$ from~\eqref{eq:marginG}. Because
$(p-C)(R_F(p) - R_F(q)) = \gamma p(R_E(p) - R_E(q))$, the result is
independent of the pair weights (\texttt{comparison\_reduction}), so it
suffices to show
\begin{equation}\label{eq:YF}
  Y_F := J + 2(E-C)F + (D-F^2)(1-CV) - (p-C)R_F(p)
         - \gamma\left[E^2 + D\left(1-\frac{2E}{K}\right) - pR_E(p)\right]
         \ge 0.
\end{equation}

\section{Coordinate Parametrizations and Polynomial Certificates}

Start with $x = 1$, $y = 1 + 2i$, $z = 1 + 2J_0$, $w = 1 + 2n$, and
$h = 1 + n + \delta$. Writing $a = A$ and $d = i + i^2 + J_0 + J_0^2$,
the relation $(1 + 2\delta)n = a + d - 2\delta - \delta^2$ eliminates
$n$. Parametrize the bracket $[\ell, H]$ by
\[
  F = \frac{\ell + rH}{1 + r}, \qquad r \ge 0,
\]
with $b = 1 + r$ and $M = p + q$ (the boundary $F = H > \ell$ is
handled by the leading coefficient in $r$ as $r \to \infty$, and
$H = \ell$ by $r = 0$). For each rational upper bound $V = U_1 / V_1$,
the cleared target polynomials for~\eqref{eq:Y} and~\eqref{eq:YF} are
\[
  \mathcal{P} = 2h^2 L b^2 V_1 M^2 Y, \qquad
  \mathcal{Q} = \frac{2h^2 L b^5 V_1 p K (D - E^2)}{A}\, Y_F,
\]
whose scaling prefactors are strictly positive on the active domains.

\subsection{Case I: \texorpdfstring{$\delta \le 0$}{delta <= 0} (\texttt{WeberFirst})}

Since $w < 2h$, we have $-\delta < 1/2$. Set $-\delta = s/(2+2s)$ with
$s \ge 0$, $J_0 = i + j$ with $j \ge 0$, and rescale all lengths by
$4(1+s)$. Take the chord bound
$U_1 = b(x^2 + xw + w^2 - E)$, $V_1 = bxw(E + xw)$
(\texttt{ratio\_chord}), obtained from the chords of $1/\sqrt{u}$ and
$\sqrt{u}$ on $[x^2, w^2]$ with mean $E$.

\begin{itemize}
  \item For $p = xz$ or $yz$, all coefficients of $\mathcal{P}$ are
        nonnegative (\texttt{WeberXZProof}, \texttt{WeberYZProof}).
  \item For $p = xy$, set $g = b(MF - 2D)$. When $g \ge 0$,
        \texttt{WeberXYProof} subtracts a nonnegative-coefficient
        polynomial multiple of $g$ (degree~$1$ in $r$) from
        $\mathcal{P}$, leaving only nonnegative coefficients.
  \item When $g < 0$, define
        $U = 2^{32}(r^5 j^4 (1+2j)^{10} + a^7)$ and
        $V_* = 64(a^2+j^2)(1+r)^3(1+s)^3$.
        The combined polynomial $\mathcal{Q} + Ug + V_*\mathcal{P}$
        has $343{,}200$ nonzero coefficients, all strictly positive,
        verified in \texttt{WeberMixProof.lean} (and independently in
        \texttt{verifyneg.py}). If $\mathcal{P} < 0$, then $g < 0$, and
        nonnegativity of $U, V_*$ forces $\mathcal{Q} \ge 0$. The limit
        $r \to \infty$ uses the degree-$6$ coefficient of the combined
        certificate together with the cubic coefficient of $\mathcal{P}$.
\end{itemize}

\subsection{Case II: \texorpdfstring{$\delta = s > 0$}{delta = s > 0} (\texttt{WeberSecond}, \texttt{WeberSharpCase})}

Here $z^2 + w^2 \ge 2h^2 + 2(h-1)^2$ implies $z \ge 1 + 2s$. Write
$J_0 = j + s$ ($j \ge 0$) and rescale all lengths by $B = 1 + 2s$, so
that $x = B$, $y = B(1+2i)$, $z = B(1+2j+2s)$,
$w = 1 + 2(a + i + i^2 + j(1+j+2s))$, and $h = (w + B^2)/2$, with
$A = B^2 a$ and $H = 2xh - x^2 - A$. The four nonnegative generators
are $S_0 = (H-\ell)/(2B)$, $O = w - z$, $j + s - i$, and
$j + j^2 - 2s^2 = (S_0 + sO)/B$. Set $T_0 = i + j + a + s$.

\begin{itemize}
  \item For $p = xz$ or $yz$, since $\beta_i \le 1/2$, we use
        $U_1 = 1$, $V_1 = xy$. All three coefficients in $r$ of
        $(1 + T_0)\mathcal{P}/((1+2i)B^7)$ are certified nonnegative
        (\texttt{WeberSecond.lean}).
  \item For $p = xy$ (needed only when its matching entry $c > 0$), we
        use the sharpened bound
        $U_1 = b(2w^2 - F + \ell)$, $V_1 = 2bxyw^2$
        (\texttt{ratio\_sharp}). To see this, put $g_0(d)=d-xy/d$.
        Then $g_0(x)+g_0(y)=0$, and for $x\le u\le d\le w$,
        $g_0(d)-g_0(u)\ge d-u\ge(d^2-u^2)/(2w)$.
        Thus $g_0(d)-d^2/(2w)$ is increasing. Its weighted mean is
        at least the average of its values at $x,y$ since $\beta_1\le1/2$.
        Hence $\sum_i\beta_i g_0(d_i)\ge(F-\ell)/(2w)$.
        Dividing by $\sum_i\beta_i d_i\le w$ gives the claimed bound
        on the ratio. Setting $f = \mathcal{P}/(bywB^6)$
        (quadratic in $r$) and $R = wM/2$, the $r^1$ and $r^2$
        coefficients of $(1+T_0)f$ are certified nonnegative
        everywhere, and $[r^0]f / R \ge 0$ holds for $T_0 \ge 1$.
  \item For $p = xy$, $c > 0$, and $T_0 \le 1$, put
        $u=F-\ell$, $e=E-x^2$, $Z=z^2-y^2$,
        $\sigma=x^2-C+c>0$, and $\eta=\beta_3+\beta_4$.
        Adding the first two Gram kernel rows and using $\sum_j c_j=C-E$ gives
        \[
         \eta(E-C+c)=\beta_1\sigma+\beta_2(y^2-C+c)
         \ge(1-\eta)\sigma.
        \]
        Hence $\eta(e+2\sigma)\ge\sigma$, so $\eta>0$. Also
        \[
         u=(1/2-\beta_1)(y^2-x^2)+\eta Z+\beta_4(w^2-z^2)\ge\eta Z.
        \]
        Combining these inequalities yields $ue\ge\sigma(Z-2u)$.
        If $Z>2u$ and $H>F$, use $u=r(H-F)$ and
        \[
         L\sigma\ge L(x^2-C)=(xh-x^2-A)^2+(x^2+A)(H-F).
        \]
        Multiplying by $L$ and cancelling $H-F$ gives
        $rLe\ge(x^2+A)(Z-2u)$. This also holds when $Z\le2u$.
        If $H=\ell$, then $u=0$ and $\eta>0$ forces $Z=0$.
        Thus for finite $r$ we obtain (\texttt{geometric\_constraint})
        \[
          Q_*=\frac{b^2}{B}\big[rLe-(x^2+A)(Z-2u)\big]\ge0.
        \]
        When $F=H>\ell$, the nonnegative quadratic coefficient of
        $(1+T_0)f$ already gives the bound after division by $b^2$
        and passage to the limit.
        The certificates \texttt{WeberGEOSOS} and
        \texttt{WeberSOSTAIL1}--\texttt{3} verify
        $v = NB(1+T_0)(1+r)f - mRQ_* \ge 0$ (where $N > 0$ is the
        integer denominator and $m$ is a nonnegative-coefficient
        multiplier from \texttt{geosos.json}), closing the final region
        without assuming any sign on individual coefficients of $Q_*$.
\end{itemize}

\section{Formal Verification and Reproducibility}

The Lean~\texttt{v4.36.0} formalization (54 modules, Mathlib pinned
in \texttt{lake-manifest.json}), exact JSON certificates, and
independent Python verification suite are archived at
\url{https://github.com/clearspring3/four-point-weber-lean4}.
Table~\ref{tab:modules} summarizes the module structure.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{11.0cm}@{}}
\toprule
Layer & Main modules and declarations \\
\midrule
Geometry & \texttt{WeberVector} (\texttt{vector\_margin}), \texttt{WeberWeights} (\texttt{complementary\_weights}, \texttt{strict\_radius}, \texttt{exclude\_positive\_cross}). \\
\addlinespace[2pt]
Scalar bounds & \texttt{WeberProof} (\texttt{harmonic\_reduction}, \texttt{comparison\_reduction}, \texttt{ratio\_chord}, \texttt{ratio\_sharp}, \texttt{geometric\_constraint}). \\
\addlinespace[2pt]
Endpoint comparison & \texttt{WeberEndpoint} (\texttt{disc0}--\texttt{disc3}), \texttt{WeberSlope}, \texttt{WeberPhysical} (\texttt{endpoint\_physical}). \\
\addlinespace[2pt]
Polynomial checker & \texttt{WeberPack} (\texttt{packed\_nonneg}), \texttt{WeberBridge}, \texttt{WeberHorner}. \\
\addlinespace[2pt]
Case I \& Case II & \texttt{WeberFirst} (\texttt{first\_full}), \texttt{WeberSecond} (\texttt{second\_two}), \texttt{WeberSharpCase} (\texttt{sharp\_case}). \\
\addlinespace[2pt]
Assembly & \texttt{WeberScale}, \texttt{WeberAlt}, \texttt{WeberConvert}, \texttt{WeberNumerator}, \texttt{WeberCoordinates}, \texttt{WeberRows}, \texttt{WeberLimit}, \texttt{WeberModel}, \texttt{WeberRegion}, \texttt{WeberRealize}. \\
\addlinespace[2pt]
Euclidean theorem & \texttt{WeberGram}, \texttt{WeberLink}, \texttt{WeberSorted}, \texttt{WeberFull}, \texttt{WeberDirectional} (\texttt{Mathoverflow516643.\allowbreak directional\_bound}). \\
\bottomrule
\end{tabular}
\caption{Structure of the 54-module Lean~\texttt{v4.36.0} formalization.}
\label{tab:modules}
\end{table}

The large polynomial certificates use \texttt{WeberPack} with explicit
coefficient and no-borrow bounds. \texttt{WeberHorner} verifies polynomial
multipliers, and \texttt{WeberEndpoint} proves the discriminant bounds
by direct polynomial identities. The checks require no external solver,
floating-point tolerance, or \texttt{native\_decide}. After
\texttt{lake exe cache get} and \texttt{lake build Solution}, running \texttt{lake env lean Audit.lean} prints only the
three standard axioms:
\begin{center}
\fbox{\parbox{0.98\textwidth}{\centering\fontsize{6.6}{8}\selectfont\ttfamily
'Mathoverflow516643.directional\_bound' depends on axioms: [propext, Classical.choice, Quot.sound]
}}
\end{center}
The only intentional \texttt{sorry} in the repository is the comparator
statement in \texttt{Challenge.lean}, which \texttt{Solution.lean} does
not import. With the packages in \texttt{requirements.txt} installed,
\texttt{python check.py} independently verifies all exact
JSON certificates (\texttt{geosos.json}, \texttt{out0.json},
\texttt{p2xy1.json}, \texttt{p2xy2.json}, \texttt{sostail1--3.json},
\texttt{xz0--2.json}, \texttt{yz0--2.json}) and vector expansion
identities.

\section*{Provenance and Attribution}

The project direction, problem selection, verification oversight, and
publication decisions were made by the author (Chapman Voris).
\textbf{OpenAI Codex} developed the mathematical proof argument,
searched for the exact integer polynomial certificates, wrote the
Lean~\texttt{v4.36.0} formalization, and drafted the initial technical
exposition (\texttt{Proof.md}). This HexagonMath LaTeX manuscript and
packaging were prepared with \textbf{Google Antigravity} (Gemini
coding agents). OpenAI Codex also audited and revised the manuscript.
Verification is computational and self-assessed (not
independently peer reviewed); mathematical correctness of
Theorem~\ref{thm:main} rests on the Lean~\texttt{v4.36.0} kernel check
using only \texttt{[propext, Classical.choice, Quot.sound]}.

The formal theorem statement is adapted from
\texttt{formal-conjectures} PR~\#13268~\cite{fc13268}
(Formal Conjectures Authors, Apache-2.0). This work is independent of
Google DeepMind.


\clearpage
\begin{thebibliography}{9}
\raggedright

\bibitem{mo516643}
Paradox,
``Directional cocoercivity of a four-point Fermat--Weber functional,''
MathOverflow question~516643,
\url{https://mathoverflow.net/questions/516643}.

\bibitem{mse5153729}
Paradox,
Equivalent norm formulation of the four-point directional cocoercivity question,
Mathematics Stack Exchange question~5153729,
\url{https://math.stackexchange.com/questions/5153729}.

\bibitem{fc13268}
Formal Conjectures Authors,
\texttt{google-deepmind/formal-conjectures} PR~\#13268 (Apache-2.0),
\url{https://github.com/google-deepmind/formal-conjectures/pull/13268}.

\bibitem{omega29127}
Omega,
Antipodal case and Hessian limitations for MathOverflow~516643,
\url{https://github.com/the-omega-institute/trureturing/issues/29127}.

\bibitem{sniper}
FlareZ123,
Partial results on four-point Fermat--Weber cocoercivity ($t \le 2/3$, endpoint, and restricted families),
\href{https://github.com/FlareZ123/sniper/tree/45f5eec7cb99ce77184f13448005e822bca3db9c/problems/four-point-fermat-weber-cocoercivity}{FlareZ123/sniper, commit \texttt{45f5eec7}}.

\bibitem{ranbaixin}
Ranbaixin,
Radial projection and a four-point Fermat--Weber inequality,
\url{https://github.com/Ranbaixin/four-point-weber}.

\bibitem{near}
Ranbaixin,
Stability of a four-site Weber inequality near an antipodal pair,
\url{https://github.com/Ranbaixin/lean-m516643-c0318e28}.

\bibitem{forward}
Ranbaixin,
A three-forward condition for a four-site Weber inequality,
\url{https://github.com/Ranbaixin/lean-m516643-270a8758}.

\end{thebibliography}
\end{document}